\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Multiple Equidistribution at Variable Rates for Stationary Similarities and Single Toral Rays},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\HH}{\mathrm H}
\newcommand{\II}{\mathrm I}

\newcommand{\law}{\operatorname{Law}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sm}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cK}{\mathcal K}

\newcommand{\Fil}{\mathcal F}
\newcommand{\Xb}{\overline X}

\title[Multiple Equidistribution at Variable Rates]{Multiple Equidistribution at Variable Rates for Stationary Similarities and Single Toral Rays}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
We prove a relative rigidity theorem for two-block diagonal actions on $\SL_d(\R)/\SL_d(\Z)$ with variable time steps and an auxiliary system of unrestricted entropy, using an endpoint code recording the endpoint lattice and total elapsed time. As our main application, we establish almost-sure joint product Haar statistics $m_X^{\otimes r}$ across menus of $\exp(o(N))$ observation schedules at arbitrarily slowly separating times (with bounded local multiplicity and linear horizon) for both (i) expanding block similarities driven by arbitrary two-sided stationary ergodic finite-alphabet processes satisfying a conditional affine-span hypothesis (even with unequal contractions, overlaps, rotations, and predictable delayed weights), and (ii) single diagonal rays $a_t u(-v\gamma^h)\Gamma$ of arbitrary positive-entropy ergodic measures for a hyperbolic toral automorphism $\gamma\in\SL_2(\Z)$ uniformly over $|h|\le CN$. Consequences include vanishing interval Gowers uniformity norms of every order $k\ge1$ along orbits and a quantitative information bound $I(\omega_1;g\mid p,y)\le b_0\rho$ governing finite auxiliary observations, extending relative rigidity to all compact isometric auxiliary actions.
\end{abstract}

\maketitle

\section{Two sources of lattice trajectories}
Fix $n,m\ge1$, $d=n+m$, $E=\R^{m\times n}$, $q=mn$.
Write $X=G/\Gamma$, $G=\SL_d(\R)$, $\Gamma=\SL_d(\Z)$,
with Haar probability $m_X$. Let
\[
 u(x)=\sm{I_n}{0}{x}{I_m},\qquad
 a_s=\diag(e^{-ms/d}I_n,e^{ns/d}I_m).
\]
Thus $a_s u(x)a_{-s}=u(e^s x)$. Write $\cK=S(O(n)\times O(m))$
and $O_k$ for its orthogonal action on $E$ by conjugation.
Throughout, the starting point is fixed before sampling.
All limits of probabilities are weak.

\paragraph{Stationary similarities.}
Let $(\Omega,\PP,T)$ be a two-sided stationary ergodic
finite-alphabet shift. Write $p=(\omega_j)_{j\le0}$, $i=\omega_1$.
For each letter choose $s_i\in[s_-,s_+]$ with $s_->0$,
$k_i\in\cK$, $c_i\in E$. Define
\[
 A_i=a_{s_i}k_i,\quad
 \phi_i(x)=c_i+e^{-s_i}O_{k_i}^{-1}x,\qquad
 x(\omega)=\lim_{j\to\infty}\phi_{\omega_1}\cdots
                            \phi_{\omega_j}(0).
\]
Assume almost surely
\begin{equation}\label{span}
                    \operatorname{aff}\supp\law(x\mid p)=E .
\end{equation}
For each fixed $z_0\in X$ take the trajectory
$L(t)=a_t u(x(\omega))z_0$. Write
$S_j=\sum_{l=1}^j s_{\omega_l}$, $S_0=0$,
$\tau(v)=\min\{j\ge0:S_j\ge v\}$ and
$\Fil_j=\sigma(\omega_l:l\le j)$.

\paragraph{A toral ray.}
Here $n=2,m=1$. Fix hyperbolic $\gamma\in\SL_2(\Z)$
and an ergodic probability $\lambda$ invariant under right
multiplication by $\gamma$ on the row torus $\R^2/\Z^2$,
of positive entropy. Draw $v$ with law $\lambda$ and take
\[
                 L(t)=a_t u(-v\gamma^h)\Gamma.
\]
We allow one common integer $|h|\le CN$ per schedule,
uniformly. Time $t$ corresponds to $2t/3$ in the convention
$\diag(e^{-s/2},e^{-s/2},e^s)$ of~\cite{PerRays}.

\paragraph{Observation schedules.}
Fix $r,C,M$ with $r,M$ positive integers and $C>0$. At each
$N$ prescribe a finite nonempty menu of $\exp(o(N))$ schedules,
including any rules for computing weights. Each has $N$ rows of
$r$ deterministic times $t_{li}\in[0,CN]$. In each column
any unit interval contains at most $M$ entries.

Assume for each fixed $D$ that uniformly in the menu
\[
 \#\{l:\min_{i\ne j}|t_{li}-t_{lj}|\le D\}=o(N)
\]
with empty minimum infinite. Allow prescribed deterministic
weights $|w_l|\le1$. In the similarity case these can more
generally be rules measurable through
$\Fil_{\tau(\min_i t_{li}-D_l)}$, the stopped past for
deterministic delays $D_l\ge0$ with
$\#\{l:D_l\le D\}=o(N)$ uniformly for every fixed $D$.

\begin{theorem}\label{main}
In either model, on a common conull set for the prescribed
menus, for each $F_1,\ldots,F_r\in C_c(X)$ uniformly over schedules,
\[
 \frac1N\sum_{l=1}^N w_l\left(
 \prod_{i=1}^r F_i(L(t_{li}))-\prod_{i=1}^r m_X(F_i)
                             \right)\longrightarrow0 .
\]
For unit weights the joint empirical measures tend to
$m_X^{\otimes r}$.
\end{theorem}

For example, the observations at $l,2l,\ldots,rl$ have product
statistics. So do those at $l$ and $l+b_N$ whenever
$0\le b_N\le CN$ tends to infinity, using horizon $(1+C)N$. Even integer lags chosen
after observing the point are permitted in this example, as
explained at the end. Bounded lags cannot be included generally
since the pair at fixed lag lies on a graph. No estimate for a
specific rare starting point or arbitrary zero-density subsequences
is intended.

The relative result below is the main new argument. We present a self-contained reduction to finite return records and pairs on contracting leaves, detailing exactly how the auxiliary data enter (see also~\cite{PerProbes} for an alternative fixed-marginal finite-probe proof of the limiting translation step in Section~8).

\section{An auxiliary system of unrestricted entropy}
Let $Y$ be compact metrizable. Give each letter a homeomorphism
$R_i$ of $Y$, assuming there are only $\exp(o(N))$ distinct
compositions of length $N$. An example is $R_i=R_{s_i}$ from
any continuous flow. Its compositions are determined by the
letter counts. Write $U=u(E)$ and $V$ for the opposite shears
$v(w)=\sm{I_n}{w}{0}{I_m}$.

Keep the shift and $A_i$ of Section 1 but allow a general bounded
$x(\omega)\in E$ of oscillation $\le C e^{-cN}$ on cylinders
$\omega_0^N$, $c>0$, on a conull set. Suppose $\kappa_p$, the
law of $x$ given $p$, charges no zero set of a nonzero polynomial
of degree at most two, almost surely.

\begin{proposition}\label{rigid}
Let $P$ be an invariant probability on $\Omega\times Y\times X$
over $\PP$ for the transformation
\[
  F(\omega,y,g)=(T\omega,R_i y,A_i g),\qquad i=\omega_1 .
\]
If $z=u(-x)g$ satisfies
\begin{equation}\label{inn}
       \law_P(\omega\mid p,y,z)=\law_{\PP}(\omega\mid p),
\end{equation}
then $P=P_{\omega,y}\otimes m_X$. The source is initially
assumed ergodic. For the extension to general stationary sources,
the kernel and nonconcentration conditions suffice together with
the same bounds.
\end{proposition}

The result concerns the interior $X$. Section~\ref{escape}
separately excludes loss of mass. No assumption of independence
between $y$ and the past is made. Entropies involving exact
knowledge of $y$ will always be conditional entropies of
discrete observations.

\section{A finite entropy record}

Equip $X$ with the quotient metric from a right-invariant Riemannian metric
on $G$, so small left displacements move points uniformly little.
Given $p,y,z$, draw two independent futures. The corresponding
lattices $u(x)z,u(x')z$ approach one another under backward
iteration, as do the sources, and the auxiliary coordinates agree at all negative times. Thus backward Birkhoff averages
of a countable determining family of compactly supported continuous
functions agree. The ergodic component is consequently measurable
given $p,y,z$, by conditional independence of the two draws.
Restricting to typical components preserves an ergodic source and preserves the conditional future kernel by this
measurability. For a nonergodic source the component projection
may change, but its future kernel given the past stays the same
by conditioning again. The hypotheses thus persist. Assume $P$ ergodic during this proof.

Use the record from~\cite{PerRays}, recalled here. The lattice
marginal is nonatomic since $x$ given $p,y,z$ is diffuse and point
stabilizers are discrete. Take a small positive-mass precompact
chart $K$ with bounded lifts and inverses. At visits record the
gap $l$ and the right correction $\gamma\in\Gamma$ from the
previous visit. With $B$ the intervening product, the lifts satisfy
$G_{\rm now}=B G_{\rm prev}\gamma$. By Kac the gap has finite
mean at visits, hence finite entropy. The possible corrections
for gap $l$ number at most $\exp(O_K(1+l))$ by matrix norm
bounds. Record also membership in disjoint positive-mass
subcells of $K$ of diameters tending to zero in the lift and
masses at most $2^{-j}$ for cell $j$, using one label for the
rest. Such cells exist by nonatomicity. Use a dummy outside $K$.
Call this finite entropy record $D$.

Two samples with the same full source and future record differ
at the first common visit by a left upper shear. Indeed their
relative lift matrix evolves at visits by conjugation by the
intervening product. The lower block must vanish by boundedness,
and both diagonal blocks equal identity by common visits to
arbitrarily small cells, since their distances from identity
are preserved. Recurrence gives this on a conull set. Transport
back to time zero to get a $V$ displacement there as well.

\section{Why the future leaves uncertainty}
Suppose $g$ were determined by the source, $y$ and $D_0,D_1,\ldots$.
Then $D_{-1}$ would also be determined, so for $W_N=\omega_0^N$,
\[
                 \HH(D_0^N\mid W_N,y)=o(N).
\]
Indeed expand backwards, conditioning at an interior time $i$
on the source within $l$ steps, the next $l$ records and the
auxiliary state there, known from $y,W_N$.
The resulting bound per interior term tends to zero as $l$
increases by finite entropy and martingale convergence. End terms
cost at most $2l\HH(D_0)$.

Draw $b=\binom{q+2}{2}$ independent futures given $p,y,z$. With
$W$ the list of their words $W_N$, subadditivity and \eqref{inn} give
\[
 \II(W;p,z\mid y)\le b\,\II(W_N;p)
 =b(\HH(W_N)-N h_{\PP}(T))=o(N).
\]
The joint conditional entropy of their visit records given $W,y$
is $o(N)$ by the preceding bound. Almost surely the evaluations
at their $x_r$ span the dual of polynomials of degree at most two.
Until full rank, a nonzero polynomial in the kernel is almost
surely detected by the next probe. Thus for block matrices $M$,
\[
 M=\sm{A}{B}{C}{D},
\]
the map with coordinates $[u(x_r)M u(-x_r)]_{21}=
C+x_r A-D x_r-x_r Bx_r$ has kernel precisely the scalars.
Indeed identical vanishing gives $C=0$, then $B=0$ by testing
rank-one matrices, and $xA=Dx$ forces equal scalars. Its least
singular value on trace-zero matrices exceeds some $\eta>0$
outside an event of arbitrarily small probability.

Fix a compact set of $z$ and cover it by finitely many disjoint
Borel pieces of small lift diameter. Write $Z$ for the selected
lift, and use a dummy outside the compact set. For fixed
$\epsilon>0$, except on probability $\epsilon+o(1)$ we can
require the singular value bound, a first
visit to $K$ within a fixed time $L$ and a last visit by time
$N$ at some $j\ge N/2$ for every probe. This follows by
ergodicity and finiteness of $b$. Inside the compact set also
encode each first visit correction taking the propagated lift
$u(x_r)Z$ to the chosen lift at that visit. There are finitely
many choices by compactness and the bound $L$.

Consider two successful samples with the same piece, words,
records and corrections. Put $M=Z'Z^{-1}$. In the ratio of
their last lifts all right corrections cancel. Boundedness at the
last visit and expansion of the lower block imply
\[
 \|[u(x'_r) M u(-x_r)]_{21}\|\ll_K e^{-s_-N/2}.
\]
Replacing $x'_r$ by $x_r$ costs $O(e^{-cN})$. Set
$\alpha=\min(c,s_-/2)$. The trace-zero part of $M$ is
$O_\eta(e^{-\alpha N})$. Since $M$ is near $I$ and has
determinant one, $M-I$ satisfies the same estimate.

Let $Q_N$ record the piece and a grid cell of $Z$ of mesh
$e^{-\alpha N}$, encoding the outside flag separately and using a dummy there.
Only failures inside are charged. Given the above
code and success, only boundedly many cells remain. The chain
rule, including one success flag, gives
\[
 \HH(Q_N\mid y)\le\II(W;p,z\mid y)+o(N)+O_{\epsilon}(1)
                  +(\epsilon+o(1))\log|\mathrm{range}(Q_N)|.
\]
The last logarithm is $O(N)$ for the fixed compact set.
Letting $\epsilon$ decrease gives $\HH(Q_N\mid y)=o(N)$.

\section{An endpoint code for variable time steps}
Let $g_j,y_j,p_j,z_j$ denote the coordinates and corrected lattice
at time $j$, and $a_{S_j}K_j=A_{\omega_j}\cdots A_{\omega_1}$.
We show that the small grid entropy just proved forces the
conclusion already. This argument avoids passing to a flow with
an unknown initial time.

Set $L=\lceil 2s_+N/\alpha\rceil$. Use a code $C_N$ containing
\begin{itemize}
\item the grid $Q_L$ evaluated at $z_N$ for a fixed compact set,
\item the composed auxiliary map, the exact sum $S_N$ and
a $1/N$ approximation to $K_N$ in $\cK$.
\end{itemize}
The last line costs $o(N)$ bits by the composition hypothesis,
polynomially many letter counts and compact matrix nets.
Together with $y$ it specifies $y_N$. Thus
\[
 \HH(C_N\mid y)\le o(N)+\HH(Q_L(z_N)\mid y_N)=o(N)
\]
by stationarity. No entropy estimate on the auxiliary system
itself is involved.

Given this code and the prefix through $j$, use
\[
       g_j=K_j K_N^{-1}a_{S_j-S_N}u(x(T^N\omega))z_N .
\]
Until $j\le N-\sqrt N$, drop the shear, use the grid and the
approximate rotation. On the compact part the error in the
quotient metric is bounded by a constant times
\[
           e^{-s_-\sqrt N}+e^{-s_+N}+1/N.
\]
Indeed the shear contracts, a lift error grows by at most
$e^{s_+N}$ under conjugation, and rotation errors commute
with the diagonal flow. The suffix symbols themselves are not
used for this prediction.

Fix a finite continuity partition $B$ of the lattice marginal
and a future block length $r$. Write
$\mathcal G_j=\sigma(p,y,\omega_1,\ldots,\omega_j)
=\sigma(p_j,y_j)$, by invertibility. The chain rule gives
\[
 \sum_{j=0}^{N-r}\II(\omega_{j+1}^{j+r};C_N\mid\mathcal G_j)
 \le r\HH(C_N\mid y)=o(N)
\]
since each one-symbol information term occurs at most $r$ times.
Replacing $C_N$ on the left by $B(g_j)$ increases each term
by at most $\HH(B(g_j)\mid C_N,\mathcal G_j)$. The mean of
these errors becomes arbitrarily small, first fixing a compact
set with arbitrarily small exceptional probability, then taking
$N$ large. This follows by the prediction bound, stationarity,
null boundaries and the finite alphabet entropy error bound
$H_2(\delta)+\delta\log|B|$ at error rate $\delta$.

All the replacement terms are equal by stationarity. Thus
$\II(\omega_1^r;B(g)\mid p,y)=0$. Taking all $r$ and an
increasing generating sequence of continuity partitions gives
\[
 \law(g\mid\omega,y)=\law(g\mid p,y)
                  =u(x)_*\law(z\mid p,y)
\]
by \eqref{inn}. For almost every $(p,y)$ the right side is
constant for $\kappa_p$-almost every $x$. Differences of such
$x$ generate a dense subgroup of $E$. Otherwise a nonzero
linear functional integer-valued on their differences places
the $x$ in countably many parallel hyperplanes. By continuity
the conditional lattice laws are $U$-invariant.

We next show the same invariance in the remaining case, when
the conditional law of $g$ given $(\omega,y,D_0,D_1,\ldots)$
is nontrivial with positive probability.

\section{Simultaneous changes of origin}
We give details because the pairs used below can be singular.
Lift $P$ to $\Omega\times Y\times G$ by counting all representatives of
each lattice. This measure is locally finite by discreteness of
$\Gamma$ and compactness on bounded charts. Disintegrate over
$(\omega,y,UG_0)$, where $G_0$ denotes a lift.
More explicitly, multiply by a positive continuous integrable
weight, disintegrate, then divide out the weight on each fiber.
This gives nonzero Radon measures up to scale. Center at the
chosen lift $G_0$ using $t\mapsto u(t)G_0$ and denote the class
by $\sigma(\omega,y,g)$.

Right multiplication by any $\gamma\in\Gamma$ and the lifted
$F$ preserve the counting lift and permute the fibers. Uniqueness
of disintegration gives equivariance, taking a common conull set
for the countable family of iterates and right translations.
Thus the class descends to lattices. Any two good points
$g,u(t)g$ over the same source and auxiliary state admit representatives on the
very same coset, yielding simultaneously
\[
 \sigma(\omega,y,u(t)g)=(\tau_{-t})_*\sigma(\omega,y,g),
 \qquad \tau_b(a)=a+b ,
\]
as classes. Under a product $a_s k$ the class is pushed forward
by $e^s O_k$, where $O_k$ is the orthogonal action on $E$.

The class is a function of $p,y,z$ alone. Indeed lift their law
and disintegrate over the past, $y$ and the left coset. Adjoin the
independent future given $p$, then send the lift $Z$ to $u(x)Z$.
This leaves the coset and centered coordinates unchanged since
$U$ is abelian. It gives the original counting lift, proving
the assertion by uniqueness. The origin belongs to the support
almost surely. Use representatives integrating a fixed nonnegative
compact continuous bump positive near zero to one. With vague
topology these form a Polish space when requiring zero in the
support, by the countably many open-ball tests.

\section{Matching two times}
Take $l$ uniform on $1,\ldots,N$. At time $-l$ sample two
lattices independently given the entire source, auxiliary state there and the common
future record starting there. By Section 3 their ratio is a
$V$ displacement, distinct from identity with positive probability.
Choose it measurably using the first common visit. If its
parameter norm is too large replace the second sample by the
first, setting the parameter to zero on that event. To preserve both marginals, use a
symmetric cutoff in the two samples, possible since reversing
the pair negates the parameter. Exchangeability then proves the
marginal assertion. Choose the cutoff to retain positive probability
of a norm bounded away from zero.

Propagate to time zero. With $x_0$ the original $x$ and
$r=\exp(-\sum_{j=-l+1}^0s_{\omega_j})$, we have
\[
             z'=u(-x_0)v(rw)u(x_0)z .
\]
Here $w$ is bounded and its norm is bounded away from zero with
uniformly positive probability by orthogonality. Now draw a new
future given the common past, independently of everything else.
Call its value $x$ and its full sequence $\omega$. For fixed $l$,
both $(\omega,y,u(x)z)$ and $(\omega,y,u(x)z')$ have law $P$.

Take the first $j$ with $S_j=\sum_{i=1}^j s_{\omega_i}\ge-\log r$.
Write the forward product $a_{S_j}k$ and $B=r e^{S_j}O_k$.
The maps $B$ belong to a compact family of invertible similarities.
The distribution of either endpoint, with its source and class,
is bounded by a fixed constant times the stationary graph law.
Indeed at a fixed source each $j$ occurs for at most
$1+\lceil s_+/s_-\rceil$ choices of $l$, and $j\le Ns_+/s_-+1$.
Sum the integrals of the nonnegative test evaluated at $F^j$
against $P$ with these multiplicities and divide by $N$.
This uses the fixed-$l$ marginal before selecting $j$.

\section{The limiting translation}
Pull both endpoint classes back by $B$. By equivariance these
are exactly the two initial classes dilated by $1/r$, so neither
depends on the new future given the variables before that draw.
Take a subsequential joint weak limit retaining $p,x_0,w,x,B$,
the two endpoint systems with their classes, and the two pulled
classes $M,M'$. Here $r\le e^{-ls_-}$ tends to zero in probability. A fixed positive probability of
$\|w\|\ge\delta>0$ survives by the closed-set inequality.
Tightness follows from domination and compactness
of the similarities, whose normalized action is continuous.
Domination persists under weak limits by continuous tests. Thus
each endpoint remains on the true graph, on its good set.
The conditional law of $x$ given $p,x_0,w,M,M'$ remains
$\kappa_p$: approximate the kernel applied to any continuous
test by continuous functions in $L^1$ of the unchanged past
marginal. This argument does not condition on $B$.

Before forward propagation the relative matrix is
$u(x-x_0)v(rw)u(x_0-x)$. Its lower block is
$-r(x-x_0)w(x-x_0)$, its diagonal blocks differ from identity
by $O(r)$ and its upper block is $O(r)$. Hence the limiting
endpoints, over exactly the same shifted source and auxiliary state, differ by
$u(BQ(x))$ where
\[
                        Q(x)=-(x-x_0)w(x-x_0).
\]
Simultaneous change of origin on the good set, then pulling
back, yields $M'=(\tau_{-Q(x)})_*M$ projectively for
$\kappa_p$-almost every probe.

When $w\ne0$, the differences of these $Q(x)$ generate a dense
additive subgroup of $E$. Otherwise some nonzero linear functional
would be integer-valued on it by the structure of closed subgroups
of Euclidean space. Yet every such functional applied to $Q$ is
nonconstant. On rank-one inputs $t=ab^t$ the quadratic part is
$-(b^t w a)ab^t$, and the product of the two nonzero scalar
polynomials after applying the functional cannot vanish identically.
Countably many level sets then have zero $\kappa_p$ mass.

\section{From translations to Haar probability}
On $w\ne0$, continuity of translations now makes $M$ relatively
invariant under all translations. Proportionality is closed here
since the translated Radon measures and $M$ are nonzero. The
positive proportionality factor is a continuous character, by
testing against compactly supported functions. Removing its
exponential density leaves a translation-invariant Radon measure.
Thus $M$ has density proportional to $\exp(\ell(t))$ for a real
linear functional $\ell$.

This event has positive probability and is preserved by $B$.
Endpoint domination therefore gives positive probability of an
exponential class under $P$ itself. This property is measurable
by the injective continuous parametrization by slopes after
normalization. It is invariant, so holds almost surely by
ergodicity. The slope norm shrinks by $e^{-s_i}$ at each step.
Stationarity forces slope zero. The counting lift thus has
Lebesgue conditional classes along $U$, which implies
$U$-invariance by fiber integration. Descending and conditioning
on the full source and $y$ gives $U$-invariant lattice laws $\nu_{\omega,y}$
almost surely, first on a countable dense subgroup and then by
continuity.

\paragraph{Conclusion in both cases.} For any such probability $\zeta$, $(a_s)_*\zeta\to m_X$ as
$s\to\infty$. Smooth first along $U$, leaving $\zeta$ unchanged,
then on the left in a small neighborhood in the opposite block
parabolic. The product map is a local diffeomorphism, so the
result is absolutely continuous. Its translates converge to Haar
by Howe--Moore mixing and $L^1$ approximation. The parabolic
motions stay uniformly small under forward conjugation. Test
against compactly supported continuous functions and shrink the
neighborhood. Compact block rotations preserve this convergence.
Consequently
\[
 \nu_{T^j\omega,y_j}=(A_{\omega_j}\cdots A_{\omega_1})_*\nu_{\omega,y}
                         \ \longrightarrow\ m_X .
\]
The left side has fixed distribution. Hence $\nu_{\omega,y}=m_X$
almost surely, proving Proposition~\ref{rigid}.\hfill$\square$

\section{No loss of mass}\label{escape}
Let $\Xb$ be the closure of $X$ among closed subgroups of $\R^d$.
Equip closed subgroups with the Chabauty topology, equivalently
Hausdorff convergence of their unions with infinity in the one-point
compactification of $\R^d$. Limits are closed subgroups by passing
to limits of differences. The space is compact metrizable, and the
linear action is jointly continuous. The usual lattice space embeds
with its original topology. In fact, a sequence leaving compact sets
has a subsequence of shortest vectors tending to zero by Mahler's
criterion. Their integer multiples give a full line in each limiting
subgroup after passing to convergent directions. This precludes
a lattice limit, and convergence in an ordinary lattice chart gives
closed-set convergence directly.

A boundary subgroup $H$ has nonzero identity component $W$ and
proper linear span. For the latter, otherwise extend a nonzero
vector in $W$ to a basis from $H$ and scale that vector in its line
to give determinant of absolute value strictly between zero and one.
Approximate the basis by lattice vectors, contradicting integrality.
Here we use the elementary description of closed additive subgroups
as a vector space plus a discrete subgroup of its orthogonal
complement. Indeed remove a maximal vector space, and any sequence
of remaining nonzero elements tending to zero would give another
line. The map $H\mapsto W$ is Borel. The incidence condition
$v\in W$ is closed by testing rational multiples of $v$, and
compactness of each Grassmannian gives measurability of dimension
and continuity on each dimension stratum.

Fix a continuous nonnegative compactly supported radial bump $\phi$
equal to one near zero. Give $H$ Haar measure $\eta_H$ normalized
by $\eta_H(\phi)=1$. This varies vaguely continuously. On a given
compact set a finite cover by sufficiently small balls uniformly
bounds mass, since each occupied ball can be translated by a
subgroup element into the plateau. Any vague subsequential limit
is normalized, supported on the limit subgroup and translation
invariant there by approximation of each subgroup element. Use
uniqueness. Thus
\[
 \delta_i(H)=\log\eta_H(\phi\circ A_i)
\]
is bounded continuous. On lattices it equals the increment under
$A_i$ of $\mathcal H(L)=\log\sum_{\ell\in L}\phi(\ell)\ge0$.

\begin{lemma}\label{boundary}
Assume the conditional law of $x$ given $p$ charges no proper
affine hyperplane almost surely. If an invariant law on $\Omega\times Y\times\Xb$ as in \eqref{inn} satisfies $\int\delta_i(g)\,dP
\ge0$, it gives the boundary zero mass.
\end{lemma}
\begin{proof}
The interior and boundary restrictions separately retain \eqref{inn}
since membership is decided by $z$. The mean increment on the
interior vanishes by truncating the finite height and using bounded
convergence on the differences. Suppose the normalized boundary
restriction exists. Its $W$ almost surely splits into top and bottom
parts. Indeed, for any subspace, along successive products of the
$A_i$ the distance to the set of split subspaces tends to zero.
Use a basis adapted to the projection onto the bottom block.
The top components of the remaining basis vectors shrink relative
to the bottom, and block rotations preserve the distance to the
split set. Stationarity gives the assertion.

Condition on $p,y,z$. If the identity component of $z$ contains
$(v,w)$ with $v\ne0$, its intersection with the bottom must be
the entire bottom. Otherwise splitting after applying $u(x)$
would require $w+xv$ to lie in that proper intersection, imposing
a forbidden affine equation. Thus either $W$ is a nonzero subspace
of the bottom or it contains the whole bottom. In both cases the
Euclidean Jacobian $J_i(W)$ of $A_i:W\to A_iW$ exceeds one
uniformly, since $W$ is proper.

More explicitly $\log J_i(W)$ is $ns_i\dim W/d$ in the first
case and $ms_i(n-\dim W_{\rm top})/d$ in the second.
Let $M(H)$ be the integral of $\phi$ against Euclidean volume on
each coset of $W$, summed over the discrete quotient. It is finite,
positive and measurable. For small enough $r$ the integral of
$\phi(\cdot/r)$ against $\eta_H$ is $r^{\dim W}$ times the integral
of the restricted radial bump on $W$, divided by $M(H)$.
This also verifies measurability. Change variables on each coset:
\[
 \delta_i(H)=\log M(A_iH)-\log M(H)-\log J_i(W).
\]
The coboundary is bounded, so its mean vanishes by truncation.
The boundary thus has strictly negative mean increment, which
proves the lemma.
\end{proof}
This step allows a nontrivial discrete quotient even on the
boundary. For example in two blocks of size two the direct sum of
one bottom line and a unimodular lattice in a complementary
top-bottom coordinate plane is a boundary subgroup. Lower shears
fix the pure bottom line. There is no reason to infer that a
nonzero bottom component must always exhaust that block.

\section{The similarity process}\label{apps}
We verify the nonconcentration required in Proposition~\ref{rigid}.
For $\theta_p=\law(x\mid p)$ on the fixed compact attractor,
\eqref{span} implies there exist $\delta,\epsilon>0$ and a set
of pasts of positive probability on which
\[
   \sup_H \theta_p\{y:\dist(y,H)<\delta\}\le1-\epsilon ,
\]
where $H$ ranges over affine hyperplanes. Indeed use compactness
of the relevant unit normals and offsets and then countable
choices of the constants. Almost every path returns to these
pasts infinitely often by ergodicity.

Fix a typical initial past. The return assertion holds for almost
every conditional continuation. If $\theta_p$ charges a polynomial
zero set, choose such a nonzero polynomial of least degree. At
almost every point of the positive-mass part its gradient is nonzero,
since a nonzero partial derivative has smaller degree. Given the
first $N$ letters, the conditional mass of this zero set tends
to one along almost every such continuation by martingale
convergence. But the law is the image of $\theta_{p_N}$ by a
similarity of ratio $e^{-S_N}$. Pulling the zero set back inside
the bounded attractor puts it within $O(e^{-S_N})$ of a hyperplane,
by Taylor expansion at the realized regular point. This contradicts
the returns. The polynomial may be chosen after fixing $p$ since
this martingale argument takes place in its conditional space.
The diameter hypothesis follows from contraction.

Write $Z_j=(A_{\omega_j}u(c_{\omega_j}))\cdots
(A_{\omega_1}u(c_{\omega_1}))z_0$ and
$g_j=u(x(T^j\omega))Z_j$. The similarity recursion gives
\[
 g_{j+1}=A_{\omega_{j+1}}g_j,\qquad
 g_j=K_j L(S_j),\qquad K_j=k_{\omega_j}\cdots k_{\omega_1}.
\]
Thus $Z_j$ is known through time $j$. For clarity we first
prove Theorem~\ref{main} for one column of times $t_l$.
Take real weights bounded by one, reducing complex weights to
components. Fix a nonnegative Lipschitz function $\eta$ supported
in $[-\epsilon,\epsilon]$ of integral one, $0<\epsilon<1$.

\subsection*{Encoding physical times}
For a schedule define the function on the real line
\[
      h_N(t)=\sum_{l=1}^N w_l\,\eta(t-t_l).
\]
These functions and all translates have common uniform bounds
and Lipschitz constants by the unit interval condition. Use the
compact metric space $Y$ of functions with these bounds in the
topology of uniform convergence on compact intervals. Translation
$R_s h=h(s+\cdot)$ is a continuous flow. Put
$y_j=R_{S_j}h_N$. These marks evolve by $R_{s_{\omega_{j+1}}}$,
which fits the composition hypothesis of Proposition~\ref{rigid}.

To test a martingale at step $j$ replace $w_l$ in this mark by
$w_l\mathbf1_{\{\tau(t_l-D_l)\le j\}}$. The replacement is
$\Fil_j$-measurable by stopped measurability and $S_j$ is known.
Denote the modified mark by $\widehat y_j$. Enlarge the uniform
bounds defining $Y$ at the outset to include these partial sums.
For each fixed $B>0$, the marks agree on $[-B,B]$ except at
at most
\[
  (1+2(B+\epsilon)/s_-)\,\#\{l:D_l\le B+\epsilon\}
\]
indices. Indeed an omitted visible term has
$S_j<t_l-D_l$ and $|S_j-t_l|\le B+\epsilon$. Thus the mean
difference of any continuous test of the marks tends to zero
by compactness, first taking $N$ large and then $B$ large.

Take $J=\lceil(CN+1)/s_-\rceil+1$. Consider the empirical
probability on $\Omega\times Y\times\Xb$ of
$(T^j\omega,y_j,g_j)$ for $0\le j<J$. Every subsequential
limit is invariant and projects to $\PP$ almost surely. We verify
\eqref{inn} simultaneously over schedules.

\subsection*{Recovering the kernel and the rotations}
For a future cylinder test $f$ of range $r$, multiply
$(f-\EE(f\mid p))(T^j\omega)$ by bounded continuous tests
of the shifted past, $\widehat y_j$ and $Z_j$. Each weight is
known through $j$. In each residue class modulo $r+1$ these
products are bounded martingale differences. Azuma and the menu
bound give summable probabilities $\exp(-c_\delta N+o(N))$
of average error above any fixed $\delta>0$. Use countable dense
test families. Approximate the past conditional mean by continuous
past cylinders in $L^1$ and apply Birkhoff also to the absolute
errors. Replace the marks back and use continuity of $x$ and
the action on $\Xb$. This gives \eqref{inn} for every limit.
The mean height increment is nonnegative by telescoping from a
compact set of initial points. Lemma~\ref{boundary} and
Proposition~\ref{rigid} therefore give conditional Haar given the
source and the whole mark.

This conclusion persists upon including $K_j$ in the limit.
Write $\beta=(\omega,y)$ and denote the extra coordinate by $k$.
It updates by $k\mapsto k_i k$. Smooth by right multiplication by
an independent small rotation of bounded Haar density. This
commutes with the dynamics. The smoothed law is bounded by a
constant times $P_\beta\otimes dk\otimes m_X$. Its conditional
lattice laws given $(\beta,k)$ are thus absolutely continuous.
Their forward translates converge to Haar by mixing, as the
diagonal times grow and rotations range over a compact group.
By equivariance and stationarity these conditional laws must
already be Haar. Let the smoothing shrink to identity. Product
with fixed Haar passes to weak limits. This proves the assertion
without assuming a subexponential number of rotation products.

\subsection*{Returning to the given times}
Write $F^\circ=F-m_X(F)$, $F\in C_c(X)$, extended to the
boundary by the corresponding constant. Integrate the continuous
test
\[
     \int_0^{s_{\omega_1}} y(u)\,
                  F^\circ(a_u k^{-1}g)\,du .
\]
Its limiting mean vanishes by conditional Haar. Concatenating
the integrals over successive steps and using $J=O(N)$ gives
\[
       \frac1N\int_0^{S_J} h_N(t)\,F^\circ(L(t))\,dt\to0 .
\]
The right endpoint covers all bumps. At most $O(M)$ terms lose
mass at zero. The remaining discrepancy from the desired sum is
at most $\sup_{|u|\le\epsilon,g\in\Xb}|F(a_u g)-F(g)|$.
Take a countable sequence $\epsilon\downarrow0$. This proves
the one-column assertion. The true translated marks have the
exact update law, while their predictable approximations were
used only inside the martingale tests.

\paragraph{Why delay matters.}
If a positive fraction of the allowed delays stay bounded along
a subsequence, a fixed finite collection of predictors and tests
can defeat the conclusion. At stopping time $j=\tau(t_l-D_l)$
the point $L(t_l)$ lies on a bounded $U$ patch through the
known lattice $a_{t_l-S_j}K_j^{-1}Z_j$ for these indices:
the shear norm is at most $e^{D_l}\sup\|x\|$. For each center
in $\Xb$ such a compact patch misses an open ball in $X$, since
it lies in the boundary or is a smooth image of dimension at
most $mn<d^2-1$. By continuity and compactness finitely many
nonnegative compact bumps of Haar integral one suffice, some
bump vanishing on the patch for each center. Select the first
such bump using the known data. Taking its selection indicator
as weight, separately for each bump and zero off the bounded
delays, the sum of discrepancies is minus the bounded-delay
proportion.

\section{Two ends of a hyperbolic toral orbit}\label{toral}
We use the coding of~\cite{PerRays}. Replace $\gamma$ by $\gamma^2$
and work on each ergodic component. There are at most two,
interchanged in the two-component case, and each has positive
entropy by the power formula and conjugacy. Indeed the fixed
space of the squared Koopman operator consists of the $1,-1$
eigenspaces, each of dimension at most one. Odd translates can
be handled by applying the result also to $v\gamma$.

Choose $h_0>0$ and $G_0\in\SL_2(\R)$ with
\[
  \diag(e^{-h_0},e^{h_0})G_0=G_0\gamma^{-2},\qquad
  F=\diag(e^{-h_0},e^{h_0},1).
\]
On the compact torus of lattices
\[
   M(v)=\diag(G_0,1)u(-v)\Z^3=u(w)\diag(G_0,1)\Z^3,\quad
   w=-vG_0^{-1}\pmod{\Z^2 G_0^{-1}},
\]
$F$ implements $v\mapsto v\gamma^2$. The period lattice in the
formula for $w$ is preserved by the action
$w\mapsto(e^{h_0}w_1,e^{-h_0}w_2)$. Denote the ergodic law on
this torus by $\lambda_0$. Use $B=a_{h_0}$.

Take a finite partition into sufficiently small cells admitting
bounded lifts of $w$ with small diameter. For points with equal
symbols at two consecutive times, their within-cell difference
propagates by the displayed linear map without a period correction.
Indeed the sum of the two relevant diameter bounds is less than
the shortest nonzero period, also for the inverse map. Thus the
two-sided partition generates. Denote the corresponding names
read in the $F$ and $F^{-1}$ directions by $\omega^+,\omega^-$
respectively and their laws by $\PP_+,\PP_-$. We always use the
same partition in both orientations.

Let $x_+$ be the first lifted coordinate of the current cell,
$x_-$ the second, each on its oriented name. Agreement through
times $0,\ldots,N$ in that orientation bounds its variation by
$C e^{-Nh_0}$. These coordinates therefore have continuous versions
on the compact symbolic supports by uniform extension. On a
common past the other coordinate agrees exactly. The conditional
law of the relevant $x_\pm$ given its past is nonatomic. The
conditional probability of the realized next $N$ symbols is a
product of successive one-step probabilities, whose negative log
divided by $N$ tends to the positive entropy by Birkhoff. The
conditional name has no atoms and is determined by the past
and the varying coordinate.

For $M$ with law $\lambda_0$, fix $C<\infty$ and at horizon $N$
allow any integer $j$ with $|j|\le CN$. Record for $0\le k<J$
\[
  \omega_k^+=\omega^+(F^{j+k}M),\qquad
  \omega_k^-=\omega^-(F^{j-k}M),\qquad
  g_k=B^k F^j M .
\]
Here $J=\lceil CN/h_0\rceil+2$, and each $\omega_k^\pm$ is a full name. The two sources advance
by one shift while the target advances by $B$. On a common conull
set for all integer $C$, every subsequential empirical limit for
arbitrary choices of $j$ is invariant and its two individual
source marginals are $\PP_\pm$. For any fixed bounded measurable
source test imposed beforehand, two-sided Birkhoff gives the
required uniformity by differences of partial sums with endpoints
bounded by $O_C(N+J)$. The joint source law is not specified in advance.
For shift $h=2j$ the trajectory at $kh_0$ is obtained from $g_k$
by applying $\diag(G_0^{-1},1)$. For $h=2j+1$ use $v\gamma$
in place of $v$, enlarging $C$ by a constant if needed.

\subsection*{Marks on the toral ray}
Adjoin to the empirical law a sequence of marks in $[-1,1]$,
viewed from index $k$ under the bilateral shift, with zeros
outside the recording interval. Denote the shifted sequence by
$y_k$. Allow also marks in any fixed compact metric space with
a fixed dummy. It suffices that, for every fixed window of
offsets about $k$, the marks in that window be approximable
in mean by functions of the original symbols on $[j-k,j+k]$.
Here and below we use bounded metrics on compact mark spaces.
The approximants must be prescribed before sampling for each
schedule and shift, with the mean error tending to zero uniformly.
We will obtain deterministic error bounds.

Write $u_+(r)=u((r,0))$, $u_-(r)=u((0,r))$. The lattice
\[
        z_{+,k}=u_+(-x_+(\omega_k^+))g_k
\]
is measurable through $j+k$ in the original orientation. Indeed
$g_k=B^k F^{-k}(F^{j+k}M)$ and $B^k F^{-k}$ centralizes
$u_+$. Given that past the only variation at $j+k$ is the
shear by the difference in $x_+$. The analogous statement holds
at the other end in reverse time since $B^k F^k$ centralizes $u_-$.

Multiply a centered future cylinder of range $r$ at the positive
end, centered by its conditional mean given the positive past,
by a bounded past cylinder there, a finite cylinder at the
negative end, and continuous tests of $z_{+,k}$ and a fixed
mark window. Use the approximating marks. The opposite cylinder
uses original indices at most $j-k+O(1)$. For all sufficiently
large $k$ the weight is thus known through $j+k$, and the product
is known through $j+k+r$ with conditional mean zero at $j+k$.
Azuma on residues modulo $r+1$ allows the subexponential menu
and $O(N)$ possible shifts. Repeat with orientations reversed.

Impose the countable Birkhoff and approximation tests as before
and replace the marks back. Every joint limit has the property
that each oriented name given its own past, the entire other
name, the mark sequence and its own corrected lattice has its
original past kernel. Only fixed opposite windows were used
before passing to the limit.

Put $x=(x_+,x_-)$ and $z=u(-x)g$. Given the opposite name
the partial correction can be replaced by $z$. Iterated
conditioning on products of the two future tests gives
\[
 \law(\omega^+,\omega^-\mid p_+,p_-,y,z)=
 \PP_+(\cdot\mid p_+)\otimes\PP_-(\cdot\mid p_-).
\]
Forgetting $y,z$ preserves this formula. Thus \eqref{inn} holds.
The product of two diffuse scalar laws charges no nonzero
polynomial zero set, by successive one-variable conditioning.
The source oscillation bound holds for the two coordinates,
and nonergodic joint sources are allowed. The initial lattices
belong to a common compact torus, so the limiting mean height
increment is nonnegative. Lemma~\ref{boundary} and
Proposition~\ref{rigid} yield conditional Haar even given the
entire mark. The factor $\diag(G_0,1)$ is removed by a fixed
left translation commuting with $a_t$.

\section{Several observations of one orbit}
Expand each product in Theorem~\ref{main} into centered functions
and means. For each nonempty subset of centered factors, choose
the latest time $t_l$ in that subset per row, breaking ties by
column index. Split by the selected column, using zero weights
on rows outside each part. The latest times have multiplicity
at most $rM$ per unit interval even before splitting. Denote the gap to the second latest
in this subset by $\Delta_l$, infinite for a singleton.
We may normalize the centered factors to be bounded by one.

\paragraph{Similarity case.}
Take $D'_l=\min(D_l,\Delta_l/2)$, using $D_l=t_l$ if the
weights are deterministic. For the new weight multiplying the
latest factor, evaluate all earlier factors at the trajectory
given by the partial similarity expansion through
$j=\tau(t_l-D'_l)$, using zero for the remaining tail.
The old weight is known by this time because
$t_l-D'_l\ge\min_i t_{li}-D_l$. The change of parameter in
$E$ is $O(e^{-S_j})$. Thus at an earlier time $t'$ the resulting
left shear has norm
\[
           O(e^{t'-S_j})=O(e^{-\Delta_l/2}).
\]
Its effect is negligible on average by separation and uniform
continuity on $\Xb$. The one-column assertion now applies
to the new weights with delays $D'_l$. This proves cancellation
for each nonempty subset.

\paragraph{Toral case.}
Bin the latest times as $t_l=kh_0+v_l$ with $0\le v_l<h_0$.
Split additionally by occurrence number in each bin, bounded
in terms of $M,h_0$. On a layer keep at each occupied $k$ a
mark consisting of $v_l$, the deterministic row weight and all
earlier centered values in the subset. At unused indices put a
zero weight. These are compact marks. We check the window
approximation required above.

Knowledge of symbols on $[j-k,j+k]$ determines the lifted
coordinates at $j$ up to $O(e^{-kh_0})$ by using each orientation.
Pick one representative for each nonempty word. For an offset
$|a|\le B_0$ and a row assigned to bin $k+a$, every earlier
time $t'$ in its subset satisfies
\[
        t'\le(k+B_0+1)h_0-\Delta_l .
\]
Thus using the representative changes this lattice by a shear
of norm $O(\exp((B_0+1)h_0-\Delta_l))$ in the conjugated
coordinates. For fixed $B_0$ the mean error tends to zero
by separation. A bad row affects at most $2B_0+1$ windows.
The present mark times the latest centered test, evaluated after
the residual time $v_l$ and the fixed coordinate correction,
therefore has limiting mean zero by conditional Haar. Sum over
the bounded number of layers and multiply by $J/N=O(1)$.
This proves the toral assertion.

Product tests determine vague convergence and the limiting
product probability has full mass, proving weak convergence.
Countable dense tests suffice by uniform approximation. The
null set may depend on the prescribed menus.
\hfill$\square$

\paragraph{Choosing a diverging lag.}
For pairs at $l$ and $l+h$ include all integer candidates
$0\le h\le CN$ in the martingale estimates. These estimates
apply before restoring the approximations. The deterministic
bounds on the resulting errors go to zero along any selection
$h=h_N\to\infty$. Hence the conclusion holds even if this choice
uses the sampled point. More generally the same reasoning works
along selected subsequences of the menu satisfying the separation
and delay conditions. An unrestricted choice of weights after
sampling would permit taking signs of a centered test and cannot
be allowed.

\section{How much auxiliary information is allowed?}
Proposition~\ref{rigid} admits a sharper version. Remove the
bound on the number of auxiliary maps and assume only
\[
             \liminf_{N\to\infty}\frac1N\HH(y_N\mid p,y)=0 .
\]
This entropy is discrete given the conditioning. Enumerate words
of length $N$ and index each reached point by the first word
taking $y$ to it. The finite index and the endpoint determine
one another given $y$, and the index is Borel.

Indeed choose a subsequence on which the ratios are summable.
After conditioning additionally on the component label, the
average conditional entropy of the index cannot increase. Hence
almost every component has vanishing ratios on this subsequence.
In Section 5 encode the endpoint index instead of the composed
map and charge $\HH(C_N\mid p,y)$ throughout. The code and
$(p,y)$ specify $y_N$, so the grid charge is still bounded by
$\HH(Q_L(z_N)\mid y_N)$. The chain rule there already conditions
on $(p,y)$ and the prefix. All remaining arguments apply without
change. The subsequence suffices since the one-block information
being bounded is independent of $N$.

\paragraph{No positive universal threshold.}
Take $n=m=1$, independent binary symbols with probability
$\theta\in(0,1)$ of one, $s_i=\log2$, $c_i=i/2$, $k_i=I$.
Let $Y=\Xb$, $R_i y=A_i u(c_i)y$. Draw $y$ independently
with Haar law and put $g=u(x)y$. This law is invariant by
the recursion and conditional Haar of the updated $y$ given
the source. It satisfies \eqref{inn} since $z=y$, yet $g$ is
determined by $(\omega,y)$. The binary future is diffuse.
The $2^N$ words give distinct endpoints almost surely:
their matrices are $u(j)a_{N\log2}$ for distinct integers $j$,
and a fixed nonidentity shear fixes a Haar-null set of lattices
by countability of $\Gamma$ and the proper centralizer.
The entropy rate is exactly $H_2(\theta)$, arbitrarily small.

\subsection*{A weaker condition using finite observations}
Even positive entropy of the exact endpoint can be harmless.
Let $\mathcal B_b$ be increasing finite Borel partitions
generating the Borel sets of $Y$. Fix an integer
$A>2s_+/\alpha$, with $\alpha$ from Section 4, and put $L=AN$.
Write $V_b=(\mathcal B_b(y_j))_{N\le j\le N+L}$ and
$W^*=\omega_N^{N+L}$. It suffices that on a common subsequence
for every fixed $b$,
\begin{equation}\label{vis}
           \HH(V_b\mid p,y,W^*)/N\longrightarrow0 .
\end{equation}
The previous endpoint condition implies this because $W^*$ and
$y_N$ determine the observed names. Again take a diagonal
subsequence with summable ratios for each $b$ and condition
on ergodic components. The same hypotheses persist.

Only the case of Section 4 needs a new argument. In this case
\[
  \lim_{b\to\infty}\limsup_{N\to\infty}
       L^{-1}\HH(D_N^{N+L}\mid W^*,V_b)=0 .
\]
Indeed the backwards expansion there bounds the limsup for
any fixed $l$ by
$\HH(D_0\mid\omega_{-l}^l,D_1^l,\mathcal B_b(y))$.
Take $b$ and then $l$ to infinity. Together with \eqref{vis},
this gives
\[
      \HH(D_N^{N+L}\mid p,y,W^*)=o(N)
\]
along the subsequence. Only discrete observations of the
auxiliary trajectory inside the block are needed.

Draw the Section 4 probes at time $N$, conditional on
$p_N,y_N,z_N$. Both $p$ and $y$ are determined by $p_N,y_N$
since the maps are invertible. Let $W$ be the list of probe
words of length $L+1$. Its conditional law depends only on $p_N$.

Thus, writing $b_0=\binom{q+2}{2}$,
\[
 \II(W;z_N\mid p,y)\le \II(W;p_N)
               \le b_0\II(W^*;p_N)=o(N).
\]
The first bound follows by adding $(p,y,p_N)$ to $z_N$ in
the unconditional information and the second by conditional
independence. Each probe retains the original joint law including
the initial $(p,y)$. Consequently the joint entropy of all probe
records given $(p,y,W)$ is $o(N)$. Grid reconstruction in
Section 4 with these two charges gives
$\HH(Q_L(z_N)\mid p,y)=o(N)$. Section 5 now uses only that
grid, elapsed time and rounded rotation, with no auxiliary
endpoint in the code. This proves the assertion.

\paragraph{Strict separation.}
Take independent fair bits and let $Y=\Z_3$ be the compact
ring of $3$-adic integers with independent Haar initial state.
Use the homeomorphisms $R_i y=2y+i$. Haar is preserved and
$y_N=2^Ny+j$ with $j$ uniform on the integers from $0$ to
$2^N-1$ given $(p,y)$. These are distinct in $\Z_3$, so the
endpoint entropy is $N\log2$. Yet for the generating partitions
modulo $3^b$, the entire subsequent observed name follows
from one residue and $W^*$. Its entropy in \eqref{vis} is at most
$b\log3$. This example can use the binary similarity source
above and an independent Haar lattice.

More generally \eqref{vis} holds for any compact isometric
auxiliary action. Approximate $y_N$ by a fixed finite net.
Given $W^*$ the approximation stays equally good throughout.
For partitions with null boundaries under the stationary
marginal, the mean symbol error is arbitrarily small by
stationarity. Apply the finite alphabet entropy error bound
and refine the net. Such generating partitions exist by using
balls with null spheres.

\subsection*{A quantitative test}
Without any auxiliary complexity assumption define
\[
  \rho=\sup_b\liminf_{N\to\infty}
        \frac{\HH(V_b\mid p,y,W^*)}{N},\qquad
  J=\II(\omega_1;g\mid p,y).
\]
Under the other hypotheses of Proposition~\ref{rigid},
\[
                       J\le b_0\rho .
\]
In an ergodic component the branch giving Haar directly has
$J=0$. In the record branch put
$e_b=\limsup_N L^{-1}\HH(D_N^{N+L}\mid W^*,V_b)$.
We proved $e_b\to0$. For fixed $b$ charge the joint probe
records at most
\[
 b_0\big(\HH(V_b\mid p,y,W^*)+AN(e_b+o(1))\big)
\]
by the single-probe marginals. Run the grid argument and the
one-symbol chain rule of Section 5 with this charge. For a fixed
finite continuity partition of $g$, take the liminf in $N$,
send the reconstruction failure probability to zero, then exhaust
the space by compacts. This bounds the information of that
partition by $b_0(\rho+A e_b)$. Refine the partition and send
$b$ to infinity.

For the general law, the component label gives no information
about $\omega_1$ given $(p,y)$ by Section 3 and \eqref{inn}.
Adding it to $g$ thus bounds $J$ by the component average.
The average of component values of $\rho$ is at most $\rho$,
by monotone convergence in $b$, Fatou in $N$ and the decrease
of conditional entropy upon revealing the label. This proves
the bound. If $J=0$, invertibility and the chain rule give
$\II(\omega_1^r;g\mid p,y)=rJ$ for every $r$. Section 5 then
gives $U$-invariance and Section 9 gives the product law.

In the binary graph example in Section~14 we obtain
$H_2(\theta)/b_0\le \rho\le H_2(\theta)$. Indeed a Haar lattice
almost surely has no vertical vector other than zero, by
countability of integer vectors. A nonidentity lower shear
preserving a lattice would give such a vector by subtracting
a lattice vector with nonzero first coordinate from its image.
Hence $g,y$ recover $x$, so $J=H_2(\theta)$ by binary expansion.
The upper bound follows from the endpoint charge. Thus no
fixed positive allowance for $\rho$ suffices universally either.

\section*{Consequences and scope}
\paragraph{Uniformity on additive cubes.}
For fixed $F\in C_c(X)$ set $b_j=F(L(j))-m_X(F)$.
For every fixed order $k\ge1$ the average of
\[
        \prod_{\epsilon\in\{0,1\}^k}
        \mathcal C^{|\epsilon|}b_{j+\epsilon\cdot h}
\]
over integer cubes contained in $[0,N)$ tends to zero almost
surely, where $\mathcal C$ is complex conjugation. This gives
vanishing interval Gowers norms. Indeed there are
$\asymp_k N^{k+1}$ cubes, and all but $O_k(N^{k-1/2})$
increment vectors have subset sums separated by $\sqrt N$,
by counting finitely many slabs. Normalize their offsets by
subtracting the minimum, retaining span $D<N$. Apply the
centered-product argument to the polynomial menu of these offsets
with horizon $2N$, using $N$ rows and weights $\mathbf1_{j+D<N}$.
This gives $o(N)$ uniformly per retained vector. The exceptional
vectors contribute negligibly.

\paragraph{Context.}
The results concern the indicated block family and toral rays.
They relate to stationary products in \cite[Section 1.2.1]{PS},
the low-entropy question in \cite[Remark 1.5]{Shi} and sampling
in \cite[Problem 1.5]{SoW}. The proof uses the mixing theorem
of \cite{HM}. The fixed linear horizon and local multiplicity
bounds are substantive assumptions. There is no claim here of
external verification or priority.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.


\begin{thebibliography}{6}
\bibitem{HM} R. Howe and C. Moore. \emph{Asymptotic properties of
unitary representations}. J. Funct. Anal. 32 (1979), 72--96.
\bibitem{PS} R. Prohaska and C. Sert.
\emph{Markov random walks on homogeneous spaces and Diophantine
approximation on fractals}. \arx{1907.08090}.
\bibitem{Shi} R. Shi. \emph{Convergence of measures under diagonal
actions on homogeneous spaces}. \arx{1103.1244}.
\bibitem{SoW} O. Solan and A. Wieser. \emph{Birkhoff generic
points on curves in horospheres}. \arx{2301.10671}.
\bibitem{PerRays} T. Peronvuo. \emph{Pointwise Equidistribution on Single Diagonal Rays and Dependent Stationary Matrix Products}. Preprint, 28 December 2026.
\bibitem{PerProbes} T. Peronvuo. \emph{Finite Probes for Quadratic Translations: A Sharp Simultaneous Threshold and Weak-Limit Rigidity}. Preprint, 28 December 2026.
\end{thebibliography}
\end{document}